\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Constructive Formalization of B\'ezout's Identity, the Chinese Remainder Theorem, Euler's Totient Function, and the Fermat--Euler--Wilson Theorems in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle
\emergencystretch=1.5em

\begin{abstract}
We present a self-contained, zero-dependency Lean~4.37.1 formalization (\texttt{Modular\-Arithmetic.lean}, namespace \texttt{Modular\-Arithmetic}) of foundational elementary number theory and modular arithmetic. Building solely on Lean's core library without Mathlib or external packages, we construct and machine-check: (i) the Extended Euclidean Algorithm (\texttt{extGcd}), B\'ezout's identity over $\mathbb{Z}$ (\texttt{bezout\_identity}), coprime divisibility, and computable modular inverses (\texttt{modInv}) with uniqueness and involutivity; (ii) primality (\texttt{IsPrime}), Euclid's lemma (\texttt{prime\_dvd\_mul}), a computable sorted prime factorization procedure (\texttt{primeFactors}), and the Fundamental Theorem of Arithmetic (\texttt{fundamental\_theorem\_\allowbreak arithmetic}); (iii) the Chinese Remainder Theorem for two coprime moduli (existence in $[0,mn)$, uniqueness modulo $mn$, and an explicit ring isomorphism $\mathrm{Fin}(mn) \leftrightarrow \mathrm{Fin}\,m \times \mathrm{Fin}\,n$) together with iterated CRT for pairwise coprime lists (\texttt{crt\_list}); (iv) a computable Euler totient function (\texttt{totient}), exact formulas on primes ($\varphi(p)=p-1$) and prime powers ($\varphi(p^k)=p^{k-1}(p-1)$), and multiplicativity ($\varphi(mn)=\varphi(m)\varphi(n)$ for $\gcd(m,n)=1$) proved via the CRT bijection on reduced residue systems; and (v) Euler's theorem ($a^{\varphi(n)} \equiv 1 \pmod n$), Fermat's Little Theorem in both reduced and universal forms, and Wilson's theorem ($(p-1)!+1 \equiv 0 \pmod p$ and its primality biconditional \texttt{wilson\_iff}) proved by pairing residues in $\{2,\dots,p-2\}$ with their distinct modular inverses. All 80 theorems and 25 audited headline declarations compile cleanly under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms.
\end{abstract}


\section{Introduction}
Classical modular arithmetic forms the backbone of elementary number theory, computational algebra, and public-key cryptography \cite{gauss1801,hardy2008,ireland1990}. Its central pillars---B\'ezout's identity, unique prime factorization, the Chinese Remainder Theorem, multiplicativity of Euler's totient function, and the congruence theorems of Euler, Fermat, and Wilson---display a tight constructive architecture: explicit Euclidean witnesses yield modular inverses, modular inverses yield constructive CRT reconstruction, CRT yields both ring decomposition and totient multiplicativity, and finite list permutations and fixed-point-free involutions on reduced residues yield Euler's and Wilson's theorems directly.

This manuscript documents a single-file, dependency-free Lean~4.37.1 formalization (\texttt{ModularArithmetic.lean}, namespace \texttt{Modular\-Arithmetic}) verified directly against the Lean~4.37.1 kernel \cite{moura2021}. Every algorithm (\texttt{extGcd}, \texttt{modInv}, \texttt{minFac}, \texttt{primeFactors}, \texttt{crt2}, \texttt{crtList}, \texttt{totient}, \texttt{fact}) is explicitly computable, and every proof is archived with a verbatim \texttt{\#print axioms} audit in \texttt{anc/verification.log}.

\section{Finite List Counting and Product Permutations}

Because we avoid external finite-set libraries, Section~1 of \texttt{ModularArithmetic.lean} develops a compact combinatorial toolkit on duplicate-free lists (\texttt{List.Nodup}) using list product \texttt{listProd}, first-occurrence deletion \texttt{eraseFirst}, and Cartesian product \texttt{cartProd}.

\begin{lemma}[Bijective Counting and Product Invariance]
\leavevmode
\begin{enumerate}
\item If $l_1, l_2$ are duplicate-free lists over decidable-equality types and $f : \alpha \to \beta$, $g : \beta \to \alpha$ restrict to mutual inverses between $l_1$ and $l_2$, then $|l_1| = |l_2|$ (\texttt{length\_eq\_of\_bij\_mem}).
\item If $l_1, l_2 : \mathsf{List}\,\mathbb{N}$ are duplicate-free with $|l_1| = |l_2|$ and $l_1 \subseteq l_2$, then $\prod l_1 = \prod l_2$ (\texttt{listProd\_\allowbreak eq\_of\_\allowbreak nodup\_\allowbreak subset\_len}).
\item For all lists $l_1, l_2$, $|\mathrm{cartProd}(l_1, l_2)| = |l_1| \cdot |l_2|$ (\texttt{length\_cartProd}), and \texttt{cartProd} preserves \texttt{Nodup} (\texttt{nodup\_cartProd}).
\end{enumerate}
\end{lemma}
\begin{proof}
Each result follows by induction on $l_1$ using \texttt{eraseFirst}, which decreases list length by~$1$ (\texttt{eraseFirst\_length}), preserves \texttt{Nodup} (\texttt{nodup\_eraseFirst}), and factors out the removed element from \texttt{listProd} (\texttt{listProd\_eraseFirst}).
\end{proof}

\section{Extended Euclidean Algorithm, B\'ezout's Identity, and Modular Inverses}

\begin{definition}[Extended Euclidean Algorithm and Modular Inverse]
Define $\mathrm{extGcd} : \mathbb{N} \to \mathbb{N} \to \mathbb{Z} \times \mathbb{Z}$ by well-founded recursion on the second argument:
\[
\mathrm{extGcd}(a, 0) = (1, 0), \qquad
\mathrm{extGcd}(a, b+1) = (y,\, x - \lfloor a / (b+1) \rfloor \cdot y),
\]
where $(x, y) = \mathrm{extGcd}(b+1,\, a \bmod (b+1))$. For $n > 0$, define the canonical modular inverse $\mathrm{modInv}(a, n) := ((\mathrm{extGcd}(a,n))_1 \bmod n)_{\mathbb{N}}$ (\texttt{modInv}), using Euclidean remainder on $\mathbb{Z}$ so that $0 \le \mathrm{modInv}(a,n) < n$ (\texttt{modInv\_lt}).
\end{definition}

\begin{theorem}[B\'ezout's Identity, Coprimality, and Modular Inverses]
For all $a, b, c, n \in \mathbb{N}$:
\begin{enumerate}
\item $(\mathrm{extGcd}(a,b))_1 \cdot a + (\mathrm{extGcd}(a,b))_2 \cdot b = \gcd(a,b)$ in $\mathbb{Z}$ (\texttt{bezout\_identity}).
\item If $\gcd(a,b) = 1$ and $a \mid bc$, then $a \mid c$ (\texttt{coprime\_dvd\_of\_\allowbreak dvd\_mul\_left}). Consequently, $\gcd(a,b)=1$ and $\gcd(a,c)=1$ imply $\gcd(a,bc)=1$ (\texttt{coprime\_mul\_right}), and coprime divisors $m \mid k$, $n \mid k$ satisfy $mn \mid k$ (\texttt{mul\_dvd\_of\_coprime}).
\item If $n > 0$ and $\gcd(a,n) = 1$, then $(a \cdot \mathrm{modInv}(a,n)) \bmod n = 1 \bmod n$ (\texttt{mul\_modInv\_\allowbreak eq\_one}), $\gcd(\mathrm{modInv}(a,n), n) = 1$ (\texttt{modInv\_coprime}), modular left cancellation holds (\texttt{mod\_cancel\_left}), the inverse in $[0,n)$ is unique (\texttt{modInv\_unique}), and $\mathrm{modInv}(\mathrm{modInv}(a,n), n) = a$ whenever $a < n$ (\texttt{modInv\_involutive}).
\end{enumerate}
\end{theorem}
\begin{proof}
B\'ezout's identity is proved by functional induction on \texttt{extGcd} using $a = \lfloor a/(b+1)\rfloor(b+1) + (a \bmod (b+1))$ and $\gcd(a, b+1) = \gcd(b+1, a \bmod (b+1))$. Multiplying the B\'ezout equation $xa + yb = 1$ by $c$ and substituting $bc = ak$ yields $c = (xc + yk)a$ in $\mathbb{Z}$, hence $a \mid c$ in $\mathbb{N}$. Reducing $xa + yn = 1$ modulo $n$ yields \texttt{mul\_modInv\_eq\_one}, from which left cancellation, uniqueness, and involutivity follow immediately.
\end{proof}

\section{Primes, Euclid's Lemma, and Unique Prime Factorization}

We define $\mathrm{IsPrime}(p) :\iff 2 \le p \wedge \forall d,\, d \mid p \implies d = 1 \vee d = p$.

\begin{theorem}[Euclid's Lemma and the Fundamental Theorem of Arithmetic]
\leavevmode
\begin{enumerate}
\item If $p$ is prime and $p \mid ab$, then $p \mid a$ or $p \mid b$ (\texttt{prime\_dvd\_mul}). More generally, $p \mid \prod l$ implies $\exists q \in l,\, p \mid q$ (\texttt{prime\_dvd\_listProd}).
\item For every $n \ge 2$, trial division \texttt{minFac} returns a prime divisor of $n$ (\texttt{minFac\_spec}), and recursive extraction with sorted insertion \texttt{primeFactors} produces a non-decreasing list of primes whose product is $n$ (\texttt{primeFactors\_spec}).
\item Any two sorted lists $l_1, l_2$ of primes with $\prod l_1 = \prod l_2$ are equal (\texttt{primeFactors\_unique}). Combining existence and uniqueness gives the Fundamental Theorem of Arithmetic for every $n \ge 1$ (\texttt{fundamental\_theorem\_\allowbreak arithmetic}).
\end{enumerate}
\end{theorem}
\begin{proof}
For \texttt{prime\_dvd\_mul}, if $p \nmid a$ then $\gcd(p,a)=1$ by primality, so \texttt{coprime\_dvd\_of\_\allowbreak dvd\_mul\_left} yields $p \mid b$. For \texttt{primeFactors\_unique}, proceed by induction on $l_1$: if $l_1 = p :: t_1$ and $l_2 = q :: t_2$, then $p \mid \prod(q :: t_2)$ forces $p = r$ for some prime $r \in q :: t_2$, hence $q \le r = p$ by sortedness; symmetrically $p \le q$, so $p = q$, and cancelling $p > 0$ completes the induction.
\end{proof}

\section{The Chinese Remainder Theorem and Ring Isomorphism}

For moduli $m, n$ and residues $a, b$, define the explicit $\mathbb{N}$-valued reconstruction
\[
\mathrm{crt2}(m, n, a, b) := (a \bmod m) + m \cdot \bigl(((b \bmod n + n - ((a \bmod m) \bmod n)) \cdot \mathrm{modInv}(m, n)) \bmod n\bigr).
\]

\begin{theorem}[Two-Modulus CRT and Ring Bijection]
Let $m, n > 0$ with $\gcd(m, n) = 1$.
\begin{enumerate}
\item For all $a, b \in \mathbb{N}$, $\mathrm{crt2}(m, n, a, b) < mn$ (\texttt{crt2\_lt}), $\mathrm{crt2}(m, n, a, b) \bmod m = a \bmod m$ (\texttt{crt2\_mod\_left}), and $\mathrm{crt2}(m, n, a, b) \bmod n = b \bmod n$ (\texttt{crt2\_mod\_\allowbreak right}).
\item If $x \equiv y \pmod m$ and $x \equiv y \pmod n$, then $x \equiv y \pmod{mn}$ (\texttt{crt2\_unique}).
\item The maps $\mathrm{crtTo} : \mathrm{Fin}(mn) \to \mathrm{Fin}\,m \times \mathrm{Fin}\,n$, $x \mapsto (x \bmod m, x \bmod n)$, and $\mathrm{crtFrom} : \mathrm{Fin}\,m \times \mathrm{Fin}\,n \to \mathrm{Fin}(mn)$, $(a,b) \mapsto \mathrm{crt2}(m,n,a,b)$, are mutual inverses (\texttt{crtEquiv\_left\_inv}, \texttt{crtEquiv\_right\_inv}) and preserve modular addition and multiplication (\texttt{crtEquiv\_add}, \texttt{crtEquiv\_mul}).
\end{enumerate}
\end{theorem}

Iterating \texttt{crt2} over a list of congruence pairs $\mathrm{sys} : \mathsf{List}(\mathbb{N} \times \mathbb{N})$ defines \texttt{crtList}.

\begin{theorem}[Iterated Chinese Remainder Theorem]
Let $\mathrm{sys} = [(a_1, m_1), \dots, (a_r, m_r)]$ have positive, pairwise coprime moduli (\texttt{PairwiseCoprime}), and let $M = \prod_{i=1}^r m_i$. Then $x = \mathrm{crtList}(\mathrm{sys})$ satisfies $x < M$, $x \bmod m_i = a_i \bmod m_i$ for every $i$, and every simultaneous solution $y$ satisfies $y \bmod M = x \bmod M$ (\texttt{crt\_list}).
\end{theorem}

\section{Euler's Totient Function and Multiplicativity}

Define the list of canonical reduced residues $\mathrm{unitsList}(n) := [k \in \{0,\dots,n-1\} : \gcd(k,n) = 1]$ and Euler's totient function $\varphi(n) := |\mathrm{unitsList}(n)|$ (\texttt{totient}).

\begin{theorem}[Prime, Prime-Power, and Multiplicativity Formulas for $\varphi$]
\leavevmode
\begin{enumerate}
\item If $p$ is prime, then $\varphi(p) = p - 1$ (\texttt{totient\_prime}).
\item If $p$ is prime and $k \ge 1$, then $\varphi(p^k) = p^{k-1}(p-1)$ (\texttt{totient\_prime\_pow}).
\item If $\gcd(m, n) = 1$, then $\varphi(mn) = \varphi(m)\varphi(n)$ (\texttt{totient\_mul\_of\_coprime}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), $\mathrm{unitsList}(p) = [1, \dots, p-1]$ directly. For (2), $x < p^k$ fails $\gcd(x, p^k) = 1$ iff $p \mid x$; the maps $x \mapsto x/p$ and $t \mapsto pt$ establish a bijection between the non-units in $\{0,\dots,p^k-1\}$ and $\{0,\dots,p^{k-1}-1\}$, so $\varphi(p^k) + p^{k-1} = p^k$. For (3), the edge cases $m=0$ or $n=0$ hold trivially; for $m, n > 0$, the CRT maps $k \mapsto (k \bmod m, k \bmod n)$ and $(a,b) \mapsto \mathrm{crt2}(m,n,a,b)$ restrict to a bijection between $\mathrm{unitsList}(mn)$ and $\mathrm{cartProd}(\mathrm{unitsList}(m), \mathrm{unitsList}(n))$, since $\gcd(k, mn) = 1 \iff \gcd(k \bmod m, m) = 1 \wedge \gcd(k \bmod n, n) = 1$. Applying \texttt{length\_eq\_of\_bij\_mem} and \texttt{length\_cartProd} yields $\varphi(mn) = \varphi(m)\varphi(n)$.
\end{proof}

\section{Euler's, Fermat's, and Wilson's Theorems}

\begin{theorem}[Euler's Theorem and Fermat's Little Theorem]
\leavevmode
\begin{enumerate}
\item If $n > 0$ and $\gcd(a, n) = 1$, then $a^{\varphi(n)} \bmod n = 1 \bmod n$ (\texttt{euler\_theorem}).
\item If $p$ is prime and $p \nmid a$, then $a^{p-1} \bmod p = 1$ (\texttt{fermat\_little}). For all $a \in \mathbb{N}$ and prime $p$, $a^p \bmod p = a \bmod p$ (\texttt{fermat\_little\_all}).
\end{enumerate}
\end{theorem}
\begin{proof}
Let $U = \mathrm{unitsList}(n)$ and $U' = [(a \cdot x) \bmod n : x \in U]$. Because $\gcd(a,n) = 1$, multiplication by $a$ modulo $n$ maps $U$ into $U$ injectively (by \texttt{mod\_cancel\_left}), so $U'$ is duplicate-free with $|U'| = |U|$ and $U' \subseteq U$. By \texttt{listProd\_eq\_of\_nodup\_subset\_len}, $\prod U' = \prod U$. On the other hand, \texttt{listProd\_map\_mul\_mod} gives $(\prod U') \bmod n = (a^{\varphi(n)} \cdot \prod U) \bmod n$. Since $\gcd(\prod U, n) = 1$, left cancellation yields $a^{\varphi(n)} \bmod n = 1 \bmod n$. Fermat's Little Theorem follows from \texttt{euler\_theorem} and \texttt{totient\_prime}.
\end{proof}

\begin{theorem}[Wilson's Theorem and Primality Characterization]
Let $\mathrm{fact}(n) = n!$.
\begin{enumerate}
\item If $p$ is prime, then $((p - 1)! + 1) \bmod p = 0$ (\texttt{wilson\_theorem}).
\item For every $n \ge 2$, $((n - 1)! + 1) \bmod n = 0 \iff \mathrm{IsPrime}(n)$ (\texttt{wilson\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), the case $p = 2$ holds by computation. For $p \ge 3$, factor $(p-1)! = (p-1) \cdot \prod M$, where $M = [2, 3, \dots, p-2]$. By \texttt{prime\_sq\_mod\_one}, the only solutions to $x^2 \equiv 1 \pmod p$ in $\{1,\dots,p-1\}$ are $1$ and $p-1$ (since $p \mid (x-1)(x+1)$). Hence $x \mapsto \mathrm{modInv}(x, p)$ restricts to a fixed-point-free involution on $M$ with $x \cdot \mathrm{modInv}(x, p) \equiv 1 \pmod p$. A general pairing induction on list length (\texttt{listProd\_mod\_eq\_one\_of\_involution}) removes one inverse pair $\{x, \mathrm{modInv}(x,p)\}$ at each step and proves $(\prod M) \bmod p = 1 \bmod p$. Therefore $(p-1)! + 1 \equiv (p-1)\cdot 1 + 1 = p \equiv 0 \pmod p$. For the converse in (2), any proper divisor $1 < d < n$ divides both $n$ (hence $(n-1)! + 1$) and $(n-1)!$ (by \texttt{dvd\_fact}), forcing $d \mid 1$, a contradiction.
\end{proof}

\section{Lean~4 Verification and Provenance}

All 19 definitions/inductive types and 80 theorems in \texttt{ModularArithmetic.lean} (1{,}358 lines, 57{,}525 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 25 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
B\'ezout's identity & \texttt{bezout\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Coprime divisibility & \texttt{coprime\_dvd\_of\_dvd\_mul\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Coprime product & \texttt{coprime\_mul\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
Modular inverse law & \texttt{mul\_modInv\_eq\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Modular inverse involutive & \texttt{modInv\_involutive} & \texttt{propext, Classical.choice, Quot.sound} \\
Euclid's lemma & \texttt{prime\_dvd\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Factorization existence & \texttt{primeFactors\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Factorization uniqueness & \texttt{primeFactors\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Fundamental Thm. of Arith. & \texttt{fundamental\_theorem\_arithmetic} & \texttt{propext, Classical.choice, Quot.sound} \\
CRT left congruence & \texttt{crt2\_mod\_left} & \texttt{propext} \\
CRT right congruence & \texttt{crt2\_mod\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
CRT uniqueness & \texttt{crt2\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
CRT bijection left inverse & \texttt{crtEquiv\_left\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
CRT bijection right inverse & \texttt{crtEquiv\_right\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
CRT additive morphism & \texttt{crtEquiv\_add} & \texttt{propext} \\
CRT multiplicative morphism & \texttt{crtEquiv\_mul} & \texttt{propext} \\
Iterated list CRT & \texttt{crt\_list} & \texttt{propext, Classical.choice, Quot.sound} \\
Totient of prime & \texttt{totient\_prime} & \texttt{propext, Classical.choice, Quot.sound} \\
Totient of prime power & \texttt{totient\_prime\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Totient multiplicativity & \texttt{totient\_mul\_of\_coprime} & \texttt{propext, Classical.choice, Quot.sound} \\
Euler's theorem & \texttt{euler\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Fermat's Little Theorem & \texttt{fermat\_little} & \texttt{propext, Classical.choice, Quot.sound} \\
Fermat's Little Thm. (all $a$) & \texttt{fermat\_little\_all} & \texttt{propext, Classical.choice, Quot.sound} \\
Wilson's theorem & \texttt{wilson\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Wilson's biconditional & \texttt{wilson\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 25-declaration Lean~4.37.1 kernel axiom audit of \texttt{ModularArithmetic.lean} (namespace \texttt{ModularArithmetic}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}